\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.93in,bottom=.97in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Actively Secure MPC with Linear Communication and Quasilinear Computation in the UC Hybrid Model -- From n squared log n-Bit to n log n-Bit Prime Fields via CRT},pdfauthor={Guy Zyskind}}
\newcommand{\fmpc}{\mathcal F^{\rm abort}_{C}}
\newcommand{\fb}{\mathcal F_{\rm Check\text{-}Bounds}}
\newcommand{\fz}{\mathcal F_{\rm Check\text{-}Zero}}
\newcommand{\fc}{\mathcal F_{\rm Coin}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\soft}{\widetilde O}

\newcommand{\boxx}[1]{\mathcal I(#1)}
\newcommand{\res}[1]{[#1]_p}

\numberwithin{equation}{section}
\title{\bfseries\fontsize{16}{19}\selectfont
Actively Secure MPC with Linear Communication\\
and Quasilinear Computation in the UC Hybrid Model\\[4pt]
{\large From $n^2\log n$-Bit to $n\log n$-Bit Prime Fields via CRT}}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begin{abstract}
For $n$ parties, we reduce the prime length sufficient for linear
communication and quasilinear computation in actively secure
multiparty computation (MPC) with abort from $n^2\log n$ to
$n\log n$ bits. Bienstock, Escudero
and Polychroniadou obtain $O(|C|)$ communication and computation
for arithmetic circuits $C$ in field units up to security-parameter
and logarithmic factors. We retain both bounds at arbitrary depth
in a synchronous hybrid with their three ideal services for public
coins, bounds and zero tests.

Let $C$ have $|C|$ binary gates, $I$ inputs and $o\ge 1$ common
outputs over a prime field $\mathbb F_p$. Assume $|C|$ is polynomial
in $n$, $I+no=O(|C|)$ and $1\le\lambda\le n$. For
$b=\lceil\log p\rceil\ge c\,n\log n$ with $c$ sufficiently large,
the protocol communicates $O_\eps(|C|b)$ bits and takes
$\widetilde O_\eps(|C|b)$ bit operations in total. These counts
include preprocessing, all calls and their ideal computation.
For fixed $\eps>0$ we prove statistical universal composability
with common abort against $t<(1/2-\eps)n$ adaptive active
corruptions without erasures. The error is at most $2^{-\lambda}$ per session.

Both protocols use the Chinese remainder theorem to share wire
values. Interpolating one row at a time lets us clear all
denominators with $(n-1)!$. At $b=\Theta(n\log n)$ and with $\Theta(|C|)$ multiplications,
the earlier parameters use the space of $\Theta(n)$ field elements
per sharing.
Ours use $O(1)$. We formalize the adaptive security proof for the
three-service hybrid in Lean. We also give a protocol using private
channels and reliable broadcast whose adaptive cost depends on depth.
\end{abstract}

\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
Guy Zyskind asked whether the linear communication and computation
bounds of Bienstock, Escudero and Polychroniadou could hold under
weaker asymptotic requirements. He asked for a comparison in the
same hybrid, adaptive universal composability and a machine-checked
security proof. OpenAI's Codex (GPT-6) proposed reducing the required
prime length.

Codex developed the factorial denominator argument, the protocols
and the adaptive simulation, wrote the manuscript and formalized
the three-service security proof in Lean. Three Codex agents
independently reviewed the arguments and contributed proofs. Their
reviews led to explicit checks of frozen submissions, retained
messages, progress after successful calls and the exact time of
the ideal output preview.
\clearpage
\pagenumbering{arabic}
\section{Introduction}

How small can a prime field be if $n$ parties are to evaluate an
arithmetic circuit $C$ with active security, communication linear in
$|C|$ field elements and comparable total computation?
Bienstock, Escudero and Polychroniadou~\cite[Theorems~1 and~2]{BEP}
give an $O(|C|)$ bound for both costs, in their units, when a field
element has $\Omega(n^2\log n)$ bits. We reduce the sufficient prime
length to $\Theta(n\log n)$ bits in the regime of
Corollary~\ref{cor:fixed}. The result holds at arbitrary depth in
the hybrid with the two ideal checks and public coins specified below.

\pa{Idea}
Both protocols evaluate ordinary arithmetic circuits. The Chinese
remainder theorem (CRT) determines how the parties share a wire.
In the protocol of Garg, Jain, Mukherjee and Wang~\cite{GJMW},
each party holds one residue. After a local multiplication, a
designated party, called the king, reconstructs a masked product
and returns its reduction. Bienstock et al.\ check integer bounds
and verify products by sacrificing triples. Their masking argument
uses a determinant with a factor for each pair of interpolation
nodes. Each row of the inverse needs differences from just one
node. A common multiple for all rows is $(n-1)!$. We exploit this
in a change of the honest random tapes that keeps even the integers
revealed by verification fixed.
Hegde, Pham and Wang~\cite[Theorem~1]{HPW} obtain the $n\log n$
term for adaptive passive security via a random Toeplitz extractor
that also handles composite secret moduli.

\pa{Model}
We study statistical universal composability (UC) with common
abort in a synchronous network of private authenticated channels.
An active rushing adversary permanently corrupts up to $t$ parties
and obtains their complete states without erasures. Inputs for
each execution are registered before its first protocol traffic.
A live environment can schedule other sessions and interact with
the adversary throughout. Section~\ref{sec:sim} defines the round
interface and the ideal computation $\fmpc$, including the input
deadline, common output and right to abort after seeing the result.

We distinguish the $(\fb,\fz,\fc)$-hybrid of~\cite{BEP} from a
second model with reliable broadcast charged once per recipient.
Section~\ref{sec:residues} gives the precise interfaces.
Theorem~2 of~\cite{BEP} names $\mathcal F_{\rm MPC}$ and its proof
in Appendix~A.5 fixes the honest set. The paper does not give a
separate specification of that functionality or of changes in
corruption during a call. We specify those choices and prove
security directly, including for adaptive corruption. We treat
prime fields. The informal Theorem~1 of~\cite{BEP} refers to
general finite fields.

\pa{Parameters}
There are $I$ input elements, $G=|C|$ binary gates, $o$ public
output elements and depth $D$ counting all gates. Constants are public.
Use binary logarithms and set
\[
 N=1+I+G+o,\quad s=\lambda+2n+2\ceil{\log(N+2)}+40,\qquad
 b=\ceil{\log p},\qquad B=b+s+n\ceil{\log(n+1)}.
\]
For simplicity $\lambda\ge1$ and $p>2^s$. Implicit constants can
depend on $\eps$. The notation $\soft$ hides only powers of $\log(2B)$. We count
the prescribed traffic and total honest bit operations for a
hardwired circuit, including all service inputs, outputs and
ideal arithmetic in the hybrid. Public slot descriptions include
routing, length limits and session-local addresses. Reading
$\log N$-bit wire addresses at every party would add $O(nN\log N)$
work, within the bound of Corollary~\ref{cor:fixed}.

\begin{theorem}\label{thm}
Fix $n\ge2$, $\eps>0$ and $t<(1/2-\eps)n$. In the synchronous three-service
hybrid, the protocol statistically UC-realizes $\fmpc$ against
adaptive active corruption of at most $t$ parties with error
at most $2^{-\lambda}$ per session. It uses $O(D+1)$ rounds,
$O_\eps(KB)$ bits of communication and $\soft_\eps(KB)$ bit
operations in total, including preprocessing, with
\begin{equation}\label{eq:cost}
 K_{\rm hybrid}=N+n+no.
\end{equation}
With private channels and reliable broadcast the same guarantee
holds with
\[
 K_{\rm adaptive}=N+(D+1)s+no.
\]
For a static corrupt set in that network one may instead take
\[
 K_{\rm static}=N+s+no+(G+o)\min(n,\lambda+1).
\]
\end{theorem}

\begin{corollary}[Arbitrary-depth MPC]\label{cor:fixed}
Let $|C|=n^{O(1)}$, $o\ge1$, $I+no=O(|C|)$ and $1\le\lambda\le n$.
For $b\ge c\,n\log n$ with $c$ sufficiently large, the hybrid
protocol uses $O_\eps(|C|b)$ bits of communication and
$\soft_\eps(|C|b)$ bit operations at any depth. With the factors
suppressed in~\cite[footnote~4]{BEP}, both costs are $O_\eps(|C|)$
in field units.
\end{corollary}
\begin{proof}
Since $n\le no=O(|C|)$, we have $N=\Theta(|C|)$ and $s=\Theta(n)$.
For example, if $N+2\le(n+1)^k$, the explicit condition
$b\ge(24+2k)n\ceil{\log(n+1)}$ implies
$s+n\ceil{\log(n+1)}\le b$. Indeed
$\ceil{\log(N+2)}\le k\ceil{\log(n+1)}$ and $40\le20n$.
Thus $B=\Theta(b)$, $p>2^s$ and $K_{\rm hybrid}=\Theta(|C|)$.
The remaining logarithms in the work bound are powers of $\log b$.
\end{proof}

\pa{What the linear bound counts}
The $O(|C|)$ bound of~\cite[Theorem~1 and footnote~4]{BEP} is
$O(|C|b)$ in bits, suppressing factors in $\lambda$, $\log n$
and $\log b$. To see where the field size enters, let $W$ be the
total bit length of a single sharing, summed over the $n$ parties.
For polynomial-size circuits with $\Theta(|C|)$ multiplications
and $1\le\lambda\le n$, the residue lengths in~\cite[Section~7.1]{BEP}
and in Section~\ref{sec:residues} below give, respectively,
\[
 \frac{W_{\rm old}}{b}=\Theta_\eps\!\left(1+\frac{n^2\log n}{b}\right),
 \qquad
 \frac{W_{\rm new}}{b}=\Theta_\eps\!\left(1+\frac{n\log n}{b}\right).
\]
Indeed, the earlier parameters give total length of order
$b+\lambda+n^2\log n+\log |C|$. The determinant estimate
$n^{n^2}$ in~\cite[Sections~3.2 and~6]{BEP} contributes the
$n^2\log n$ term. Lemma~\ref{lem:den} replaces that estimate by
a common denominator $(n-1)!$ of bit length $\Theta(n\log n)$.
Our total length is of order $B$.
For $b=\Omega(n^2\log n)$ both ratios are bounded. At
$b=\Theta(n\log n)$ the earlier sharing takes the space of
$\Theta_\eps(n)$ field elements and ours takes $O_\eps(1)$.
This compares sufficient parameter choices for two protocols.
It gives no lower bound for MPC in general.

\pa{Communication at the same prime}
Take a complete execution with fixed corrupt set, common outputs,
$b=\Theta(n\log n)$ and $\Theta(|C|)$ multiplications under
Corollary~\ref{cor:fixed}. Use the published residue lengths
of~\cite[Section~7.1]{BEP} below the field size at which their
linear overhead bound applies. In Step~2 of~\cite[Procedure~9]{BEP}
every holder except the reconstructing party sends one fixed-length
residue per multiplication. Their moduli have comparable lengths,
so these messages alone cost $\Theta_\eps(|C|n^2\log n)$ bits.
Our total communication in the hybrid is $O_\eps(|C|n\log n)$
bits. For example, $n$ layers of $n$ multiplications on $n$ inputs
followed by a binary tree of additions to one output cost us
$O_\eps(n^3\log n)$ bits in total. The earlier openings cost
$\Theta_\eps(n^4\log n)$ bits on the same circuit and field.

\pa{Cost of replacing ideal calls}
In the broadcast model, with the same parameters, the adaptive
protocol uses $O_\eps((|C|+nD)b)$ bits. The static protocol uses
$O_\eps((\lambda+1)|C|b)$ bits at arbitrary depth. Total work
is quasilinear in the respective bounds. In particular, a narrow
adaptive circuit can cost more outside the hybrid.
Electing a small committee to compute
everything is a familiar alternative under static corruption
\cite[Remark~1]{HPW}. It gives no protection if the adversary can
subsequently corrupt the committee. The adaptive protocol uses all
$n$ parties. Even its range checks allow the adversary to choose
the corrupted recipients. Our field length also matches the order
of the minimum total bit length of $n$ pairwise coprime nontrivial
integer moduli, since their distinct prime divisors have product at
least $(n+1)!$. This observation is specific to one CRT residue per
party.

\pa{Proof idea}
Changing a secret by one field element need not change its integer
representative by one. We choose the difference to vanish at the
corrupted moduli and to be divisible by $(n-1)!$. This makes it
possible to compensate for the change by modifying honest dealers'
randomness. The same method preserves the entire integer that is
opened when checking a multiplication. Preserving only its field
residue could reveal information even in a run that aborts.
To check the replies on a whole layer, we use overlapping windows
of one random seed. This lets us pay for a public challenge once
per layer and compute each block of checks by convolution.

\section{Integer interpolation}

Number the parties from $0$ to $n-1$. Put $h=n-t$, $F=(n-1)!$ and
$E_{ri}=i^r$ for $0\le r<h$, $0\le i<n$, with $0^0=1$.
For $J$ of size $h$, $E_J$ denotes the restriction to its columns.

\begin{lemma}[Common denominator]\label{lem:den}
$M_J=F E_J^{-1}$ has integer entries for every $J$, and
$\|M_J\|_\infty\le h F n^{h-1}$ in the maximum row-sum norm.
In particular, for $P\ge1$ and $v\in(FP\Z)^h$,
$E_J^{-1}v\in(P\Z)^h$. If $v$ is also zero modulo a prime $p>n$,
the solution vanishes modulo $p$.
\end{lemma}
\begin{proof}
Row $i$ of the inverse is the coefficient vector, in ascending
order, of the polynomial
\[
 \prod_{j\in J\setminus\{i\}}\frac{X-j}{i-j}.
\]
Indeed, evaluating this polynomial at the nodes gives the $i$th unit
vector. The absolute denominator divides $i!(n-1-i)!$, which divides
$F$ by the binomial coefficient identity. The sum of the absolute
numerator coefficients is at most $\prod_{j\ne i,\ j\in J}(1+j)
\le n^{h-1}$. This proves even the row bound without the factor $h$.
The last assertion follows since the determinant of $E_J$ is nonzero
modulo $p$.
\end{proof}

The determinant used in the general masking lemma
of~\cite[Sections~3.3--3.4]{BEP} contains differences for every pair
of nodes. Each interpolation denominator involves only differences
from one node. This distinction removes a factor of $n$ from the
bit estimate.

\begin{corollary}[Conditional masking]\label{cor:mask}
Let $M,P$ be positive integers with $2M>P$. Let $U_r$ be uniform
on $[-M,M)^h\cap(r+P\Z^h)$ for an integer vector $r$. If
$\eta\in F\Z^h$ and $u=E_J^{-1}\eta$, then
\[
 \operatorname{SD}(E_JU_r+\eta,\ E_JU_{r+u})
 \ \le\ \sum_{i=1}^h\frac{|u_i|+P}{2M-P}.
\]
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:den}, $u$ is integral. Compare $U_r+u$ to
$U_{r+u}$ coordinatewise. In one coordinate the two progressions
lie in the same residue class, each has at least $\lfloor 2M/P\rfloor$
points, and the larger loses at most $\ceil{|u_i|/P}$ points outside
the intersection. Divide by its size, sum over the coordinates and
apply $E_J$.
\end{proof}

This gives the corresponding version of~\cite[Lemma~3]{BEP} for
the matrices used there. For nodes $1,\ldots,n$ the same argument
uses $(i-1)!(n-i)!$ and the numerator bound $(n+1)^{h-1}$.
If a field-preserving multiplier is wanted,
$F\res{F^{-1}}$ is one modulo $p$ and forces divisibility by $F$.
Our protocol instead arranges divisibility of the \emph{changes}
in the proof. Those changes can depend on the execution, so the
fixed-translation estimate alone would not suffice.

\section{Checking bounded integers}\label{sec:residues}

\pa{Residues and openings}
Set $L=2^B$. Choose $n$ distinct odd primes $\beta_i>n$ different
from $p$, taking the first available ones. Write
$c_0=\ceil{\log(1+\max_i\beta_i)}=O(\log(n+1))$ and take
\[
 w=\ceil{(256 B/n+c_0)/\eps},\qquad R=2^{tw}.
\]
Let $q_i$ be the largest power of $\beta_i$ at most $2^w$.
For $A\subseteq[n]$ put $Q_A=\prod_{i\in A}q_i$ and $Q=Q_{[n]}$,
where $[n]=\{0,\ldots,n-1\}$. For any $T$ of size at most $t$ and
$H=[n]\setminus T$ we have
\begin{equation}\label{eq:gap}
 P:=Q_T\le R,\qquad Q_H>R L^{128},\qquad Q>R^2 L^{128}.
\end{equation}
Indeed $\log q_i>w-c_0$ and $n-2t>2\eps n$.
All these integers have $O_\eps(B)$ bits, and a residue costs
$O_\eps(B/n)$ bits.

To distribute an integer $X$, send $X\bmod q_i$ privately to party
$i$. The parties perform local arithmetic modulo their respective
$q_i$. For arbitrary messages, define $X$ at $H$ to be the centered
CRT representative of the residues at $H$. A receiver collecting all
$n$ residues reconstructs the centered integer modulo $Q$. If this
integer has absolute value at most $U<Q_H/2$, it is the unique
such integer consistent with $H$. In particular, the receiver can
check a bound without knowing $H$.

\subsection{The three ideal services}\label{sec:hybrid}

We use Functionalities 1--3 of~\cite{BEP}. We spell out the
timing and reconstruction rules used here. Each call has a fresh
identifier. At its input step it records the set $H_0$ of parties
then honest and their submitted coordinates. It uses this same
snapshot for leakage and decision, even if a corruption intervenes.
A recovered integer is the centered lift modulo $Q_{H_0}$. Its
entire sharing consists of its residues at all $n$ moduli. Private
service memory is inaccessible to callers. A corruption discloses
the party's own retained inputs and outputs. After the indicated
leakage, a failed test forces common abort. On success the adversary
may still force common abort. A missing decision means abort.
Each successful test reports continuation to all parties. For
parallel calls of one step the adversary receives all offers
before deciding. The parties use only the conjunction of the
decisions. The adversary can keep its individual responses.

\begin{itemize}
\item $\fc$ samples $\lambda$ fresh uniform bits, shows them to the
adversary and on continuation delivers them to all parties.
\item $\fb[P_0,M,M]$ checks one sharing owned by $P_0$.
If $P_0\notin H_0$ it discloses the submissions of $H_0$ to the
adversary. It then discloses the recovered coordinates outside
$H_0$ in all cases. The test is $|X|\le4M$, the one-entry case
of the bound $2(Mm+M)$ in~\cite{BEP}.
\item $\fz$ takes $h$ sharings and gives all their recovered
sharings to the adversary. It tests whether every recovered
integer is zero modulo $p$. We append zero entries to fill
the last group.
\end{itemize}

These rules specify leakage even on a failed test. Independent
calls of a step run in parallel. The step must finish successfully
before the next one starts. All required submissions of that step
are fixed before any leakage of the step. No share from a corrupted
holder is needed to reconstruct a service input.

\subsection{Checks using private channels and broadcast}\label{sec:channels}

We give a second protocol that performs its own checks. It need
only realize the final MPC functionality. Its individual checks
can reveal different information from the services above.

At each checking step, parties broadcast one veto bit per party,
aggregated over the whole step. A veto or missing vote means common
abort before proceeding. A designated receiver uses the prescribed
bound test and vetoes on failure. Use zero for an absent or malformed
private message, including a field evaluation. An absent or malformed
broadcast causes common abort. This also specifies behavior on
malformed private channels prior to an abort. Honest senders store
their own coordinates locally.

\pa{Public challenges}
The following implementation gives $k$ public bits with abort in
constant rounds. Its useful guarantee applies to the joint event of
acceptance and an unfavorable challenge. Put
$\ell=\ceil{\log(n+1)}$ and work over $\F_{2^\ell}$. In parallel
blocks each party sends the evaluations of an independent uniform
polynomial of degree $<h$ at $n$ distinct nonzero points, one evaluation
per recipient. Fix all private deliveries, including defaults, before
any sum is broadcast. Each recipient then broadcasts the sum of its
received evaluations. Reject unless each vector is an evaluation word of
degree $<h$. Concatenate the first $h-t$ coefficients of the decoded
polynomials in a fixed binary basis and truncate to $k$ bits. Use
$\ceil{k/((h-t)\ell)}$ blocks.

Fix $T$ with $|T|\le t$ in advance and stop at any attempted corruption outside $T$.
Choose one dealer in $H$. Fix all tapes except this dealer's fresh
polynomials for the call. This fixes the preceding history, including
the data and pads being tested. Also fix the evaluations of the fresh
polynomials at the points in $T$, adding distinct nonzero points
to bring the count to $t$. This information fixes every other
contribution at $h$ chosen recipients in $H$ up to the first sum
broadcast. In particular even a recipient in $T$ corrupted during
private delivery can reveal only a fixed evaluation. A request
outside $T$ before that broadcast can end the trial.

The first $h-t$ coefficients in each block remain independent and
uniform. For any choice of them the last $t$ coefficients are
uniquely determined by the fixed evaluations, since their matrix is
a Vandermonde matrix times an invertible diagonal on nonzero points.
Interpolating the aggregate at the chosen $h$ recipients thus gives
these low coefficients plus a fixed offset. We have left the private
evaluations at the other points unfixed. Concatenation and truncation
give a uniform candidate. Any accepted broadcast must give this
candidate. A rushing veto can bias the conditional distribution on
acceptance, but cannot increase the probability of acceptance with
a candidate in a prescribed set. For efficiency, if the binary field is not
supplied, enumerate monic binary polynomials of degree $\ell$ and
use the usual Frobenius irreducibility test.

\pa{Checking an entire vector}
A dealer can distribute arbitrary residues. To bound their common
integer on $H$ we test linear combinations after the data and any
pads have been distributed. Each block contains $m=s$ integers
$X_j$, padded with zeros. Put $r=4s$. Draw $m+r-1$ public bits
$c_0',\ldots,c_{m+r-2}'$ and use the same bits for every block in
this call. The check for row $i\in[r]$ is an opening to party
$i\bmod n$ of
\begin{equation}\label{eq:windows}
 Y_i=Z_i+\sum_{j=0}^{m-1} c'_{i+m-1-j}X_j .
\end{equation}
Here the $Z_i$ are pads fixed before the challenge, possibly zero.
The receiver requires $|Y_i|\le U$ with $U<Q_H/2$.
At least $h\lfloor r/n\rfloor\ge s$ rows have receivers in $H$.

\begin{lemma}[Overlapping tests]\label{lem:window}
Fix the residues of a block and its pads on $H$. If some centered
$X_j$ at $H$ satisfies $|X_j|>2^{m+1}U$, the probability that all
the checks by $H$ pass is at most $2^{-a}$, where $a$ is the number
of rows assigned to $H$. This holds for arbitrary fixed pads.
\end{lemma}
\begin{proof}
Choose $j$ with $|X_j|>2U+\sum_{k<j}|X_k|$. If no such index
exists, the quantity $2U+\sum_{k<j}|X_k|$ can at most double at
each step, contrary to the hypothesis. For an honest row $i$, fix all
seed bits preceding position $i+m-1-j$. Among successful completions
the bit in that position is forced. Otherwise subtract two accepted
openings. Terms $k>j$ cancel and the pads cancel. Modulo $Q_H$, this
expresses $\pm X_j$ as the difference of two numbers of magnitude at
most $U$, plus terms of total magnitude at most $\sum_{k<j}|X_k|$.
This contradicts the minimal absolute value of the centered lift.
The $a$ forced positions are distinct. Deleting them is injective on
successful seeds, by taking the first position where two seeds differ.
\end{proof}

If several blocks are bad, apply the lemma to the first fixed bad
block. Thus sharing the seed across blocks is harmless. The row
sums are coefficients of a convolution over each local ring.

\pa{Distributed randomness}
Write $\boxx M=[-M,M)\cap\Z$. To generate $h$ shared masks at
scale $M$, each party $j$ samples $u_j$ uniformly from $\boxx M$
and distributes it. At every holder apply $E$ to the $n$ received
coordinates. Denote the resulting vector by $Eu$. This notation
specifies local operations even when a corrupt dealer sends
inconsistent values. Repeat in independent groups of $h$, discarding
unused entries. As $\|E\|_\infty\le L$, honest generation has
magnitude at most $LM$.

We use two versions of the range check.
\begin{itemize}
\item For private data of honest magnitude at most $R L^a$, use
fresh pads $Z$ generated as above at scale $R L^{a+4}$, one per row
and block. Use threshold $U=R L^{a+6}$. On a successful sound check,
each integer is bounded by $R L^{a+8}$. The pads themselves need no
check. They are used only in~\eqref{eq:windows}, and soundness allows
arbitrary pads.
\item For the king's reductions use zero pads and $U=L^2$. An honest
reduction has magnitude $<p$. The resulting bound is $L^4$.
These reductions will be identical across the executions compared
in the privacy proof.
\end{itemize}
Both thresholds ensure perfect completeness since $m\le L$.
The private check is applied to the \emph{outputs} of $E$.
This permits batching across dealers and will allow us to shift
every check pad by a prescribed multiple of $FP$.

\pa{Checking field zeros}
For $h$ bounded shared integers $W$, compute $E^\top W$ locally, pad
the last input group with zeros, and open coordinate $i$ to party
$i$. The receiver requires magnitude at most $R L^{40}$ and residue
zero modulo $p$. We use this check only for $|W_j|\le R L^{35}$, so
honest sums fit. If accepted, any $h$ honest evaluations vanish in
$\F_p$. They determine the polynomial, so $W=0\bmod p$ componentwise.
This check reveals integers to its recipients. We prove privacy
specifically for the two ways we use it.

\section{The protocols}
The two protocols share the same arithmetic. We first give the
schedule with the checks of Section~\ref{sec:channels}, then
specify all changes for the three-service hybrid.

\subsection{Arithmetic and broadcast schedule}

Use one designated king throughout. A gate has two factors $X,Y$.
For multiplication use the two incoming wires. For addition or
subtraction use their local sum or difference and the public constant
$1$. A scalar multiplication uses the scalar as a factor. Append
one copy gate $X\cdot1$ for \emph{each} output, with no further uses.
Thus there are $g=G+o$ gates to verify. This normalization bounds
integer growth even along a long chain of doublings. We pay for the
linear gates. List gates in nondecreasing order of depth, followed by the
output copies. Starting at the first unevaluated gate, take the
longest consecutive block whose factors use only earlier blocks
and inputs. This contains the rest of the current depth level,
so there are at most $D+1$ blocks. All sends in a block precede
every reply for that block. We call these blocks layers.

\pa{Preprocessing}
For each gate prepare one pair $(U,V)$ of shared masks. In groups
of $h$, dealers distribute
\[
 u_j\ \leftarrow\ \boxx{R L^5},\qquad
 v_j=u_j+p w_j,\qquad w_j\ \leftarrow\ \boxx{R^2 L^{64}},
 \qquad (U,V)=(Eu,Ev).
\]
All draws are independent unless a dependency is shown. Only $u_j,v_j$
are distributed. For each gate also prepare two independent shared
integers $A,B'$ by the mask generation procedure at scale $R L^{14}$,
and a second pair $(U_*,V_*)$ for multiplying these two integers.
The second pair uses scale $R L^{14}$ for $u_j$ and the same scale
as before for $w_j$. All groups are independent.

Privately range-check $U$ with $a=7$ and $A,B',U_*$ with $a=16$.
Large components $V,V_*$ are never used as bounded data. Their
only use is in the next operation.

\pa{Reduction}
For factors $X,Y$ and a pair $(U,V)$, each holder sends its residue
of $XY+V$ to the king. The king takes the centered CRT modulo $Q$,
reduces it modulo $p$ to a centered integer $d_0$, and sends
$d_0\bmod q_i$ to holder $i$. Check the returned coordinates with
the unpadded range test. If it passes, set
\begin{equation}\label{eq:reduce}
 Z=d_0-U.
\end{equation}
Here and below an equation on shared values specifies operations
on local residues. On an adversarial execution $d_0$ refers to the
integer determined by the honest holders. It need not equal the
intended reduction.

Apply this operation offline to $A,B'$ with $(U_*,V_*)$, obtaining
$C_*$. Finish all triples $(A,B',C_*)$ before drawing the verification
challenge. Range-check the returned reductions in a single call.

\pa{Inputs and circuit evaluation}
A party with input $x$ distributes $\res x+p\xi$ with
$\xi\leftarrow\boxx{R L^5}$, where $\res x$ is the centered
representative. Check all inputs together with the private test at
$a=7$. Acceptance closes the input phase. Evaluate each layer by
reduction, using a fresh pair per gate.
Complete the unpadded check for the entire layer before using any
returned values as inputs to later gates.

\pa{Verification}
After the last layer, draw one public $s$-bit challenge $\alpha$
and regard it as an integer in $[0,2^s)$. For every gate compute
\begin{equation}\label{eq:de}
 S_x=\alpha X-A,\qquad S_y=Y-B'.
\end{equation}
Send residues of both integers to the king, who reconstructs and
redistributes their centered reductions $d,e$ modulo $p$ as in the
reduction step. Test $d,e$ together for range. Then use the field-zero
check on all $S_x-d,S_y-e$. Complete the veto step before proceeding.
Finally apply the field-zero check to all
\begin{equation}\label{eq:sac}
 W=de+dB'+eA+C_*-\alpha Z.
\end{equation}
In particular no one opens a check involving $W$ until the returned
$d,e$ have passed both checks. The preliminary differences and $W$
will each be preserved as integers in the simulation.

\pa{Output}
Each holder broadcasts its residue of each terminal wire. Reconstruct
every centered CRT integer, abort on any malformed broadcast or
magnitude above $R L^{18}$, and return its reduction modulo $p$.
Broadcast makes the decision common. The distinct terminal gates
allow the simulator to adjust each released integer separately.

\subsection{Protocol in the three-service hybrid}\label{sec:variant}

Use the same gate equations, masks and order. Make the following
substitutions. They remove the need to generate check pads, run
window tests, elect reviewers or use broadcast.

\pa{Bounds}
Apply one $\fb[P_0,M,M]$ to each entry in the following table,
in parallel within a step. In particular the checks of short mask
components apply to the individual dealer contributions, before
multiplication by $E$.
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Checked integer & Owner $P_0$ & $M$\\
\midrule
$\res x+p\xi$ & input owner & $RL^7$\\
Ordinary $u_j$ & dealer $j$ & $RL^5$\\
Dealers' draws for $A,B',U_*$ & respective dealer & $RL^{14}$\\
King's reply for an ordinary or auxiliary gate & king & $p$\\
King's replies $d,e$ in verification & king & $p$\\
\bottomrule
\end{tabular}
\end{center}
Check each used group of draws, including those from dealers whose
index exceeds the number of used rows. Submit all four lists of short dealer contributions at a
single step. The two large components remain unchecked. Record the input deadline at common acceptance
of all input calls. For every layer wait for all replies to pass
before continuing.

\pa{Verification}
When both the circuit and all auxiliary products are fixed, call
$\fc$ in $\ceil{s/\lambda}$ parallel copies. Abort on any failure.
Concatenate their strings in index order and take the first $s$
bits for $\alpha$. After the bounds on $d,e$ have passed, concatenate
the lists $S_x-d,S_y-e$ and check them directly with $\fz$.
Only upon acceptance of every preliminary call, submit the list
of $W$ values to $\fz$. These calls replace the two uses of the
field-zero check.

\pa{Common output without broadcast}
Each holder sends its own terminal residue vector privately to
every party, keeping the same entry for itself. Each recipient
performs the reconstruction and magnitude test above and records
one veto bit for any malformed or failed opening. Each recipient
distributes its bit as the residues of the integer zero or one.
Check the resulting $n$ sharings with $\fz$ in batches, keeping
the bits separate. Deliver the local result only after every batch
accepts. Otherwise abort. A party still honest at decision time
that sent one has forced rejection, since its bit reconstructs
to one on the honest set. A malicious veto dealer may send
arbitrary residues. Its own test can cause an abort but cannot
cancel someone else's veto.

\subsection{Correctness and soundness}
\begin{lemma}[Bounds and correctness]\label{lem:corr}
When all parties follow the protocol and services continue, they
return the specified result. For fixed $T$
and its complement $H$, except with probability at most
$(D+10)2^{-s}$ before corruption outside $T$, all accepted range
checks give their stated bounds on $H$, and acceptance of all
final verification checks implies that every circuit gate is
correct modulo $p$ on $H$.
\end{lemma}
\begin{proof}
\pa{Broadcast checks}
At each range test apply Lemma~\ref{lem:window} to the first bad
block fixed before the fresh seed. The private checks in preprocessing
can be batched by scale. The total number of calls is at most $D+8$.
On a sound prefix the following are upper bounds on absolute values
at $H$. All follow by substitution, using $p,2^s,n\le L$.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Integer & Upper bound\\
\midrule
Input and $U$ & $R L^{15}$\\
$A,B',U_*$ & $R L^{24}$\\
$d_0,d,e$ and the reduction for $C_*$ & $L^4$\\
$Z$, including terminal wires & $R L^{16}$\\
$X,Y$ after a possible local addition & $R L^{18}$\\
$C_*,S_x,S_y$ & $R L^{25}$\\
$S_x-d,S_y-e,W$ & $R L^{31}$\\
\bottomrule
\end{tabular}
\end{center}
These bounds justify ordinary integer arithmetic on the small values
by~\eqref{eq:gap}. When all parties follow the protocol, the large
components have magnitude at most $R^2 L^{67}$ and the products
at most $R^2 L^{48}$. Their sums fit modulo $Q$. Then
$U=V\bmod p$ and likewise for the auxiliary pair, so every reduction
is correct. The threshold choices ensure that no honest check rejects.

For malicious behavior, the zero checks on the differences imply
$d=\alpha X-A$ and $e=Y-B'$ in the field. Substitution yields
\begin{equation}\label{eq:err}
 W=(C_*-AB')-\alpha(Z-XY)\pmod p.
\end{equation}
Both errors are fixed before the challenge, even if the large
components were arbitrary or a reconstruction wrapped. For the first
incorrect gate there is at most one passing challenge, with probability
at most $2^{-s}$. If the checks pass and the gates are correct, the
broadcast bound and~\eqref{eq:gap} force any accepted output to agree
with the terminal wires on $H$.

\pa{Hybrid checks}
For a service invocation let $H_0$ denote its actual frozen
roster. On a trial stopped before corrupting outside $T$,
$H\subseteq H_0$. Acceptance of a bound check gives a centered
lift of magnitude at most $4M$ on $H_0$. This same integer is
the lift on $H$ and on every intermediate roster by~\eqref{eq:gap}.
Honest input representatives fit $RL^7$ because $p\le L$ and
$|\xi|\le RL^5$. With $4\le L$, the inputs after checking have
magnitude at most $RL^8$. Applying $E$ to the checked dealer
draws gives at most $RL^7$ for $U$ and $RL^{16}$ for $A,B',U_*$.
King replies have magnitude at most $4p\le L^2$. These bounds
are stronger than those in the table above.

Every accepted small lift is consequently consistent on all
subsequent honest rosters. Substituting them in the local gate
formulas gives exactly the same small integers on $H_0$ and $H$
whenever $\fz$ checks a preliminary difference or a residual.
Thus~\eqref{eq:err} applies directly. The independent coin strings
give a uniform candidate $\alpha$ before any abort choices.
Showing them to the adversary before delivery does not increase
the probability of both acceptance and the one bad candidate.
For the hybrid the bound on undetected error for this fixed $T$
is therefore $2^{-s}$.

Finally, at any accepting receiver the terminal lift is small and
agrees on $H$ with that receiver's opening, hence agrees as an
integer by~\eqref{eq:gap}. All receivers still honest at decision
time must have accepted by the veto test. This proves common
correctness even when corrupted holders send different coordinates
to different recipients.

\end{proof}

\section{Privacy by translating random tapes}

We first give a deterministic change of variables for an execution
prefix. It permits changes to earlier randomness using information
available at the \emph{end} of the prefix. The actual parties never
make such changes. The simulator uses them to explain past messages
without rewinding the adversary.

\pa{Which data must be preserved}
Fix $T$ of size at most $t$ containing all parties corrupted so far. Write $H=[n]\setminus
T$, $P=Q_T$, and choose the first $h$ indices $J$ of $H$.
For a field difference $a$ define
\begin{equation}\label{eq:lift}
 \ell_T(a)=FP\,\res{(FP)^{-1}a}.
\end{equation}
The inverse is in $\F_p$. This is an odd function, congruent to $a$
modulo $p$, zero modulo $P$, and of magnitude at most $RL/2$ since $Fp\le L$.
Write $\Delta$ for the new integer minus the old one. We change
inputs only outside $T$. All messages incident to $T$, all public
messages and the complete states at $T$ must be preserved. Thus we
also preserve the observations of an adversary who corrupts only
a subset of $T$ during the prefix.

\pa{Programmed output}
An auxiliary execution may have dummy inputs outside $T$. At
release let $y_0$ be the result of clear evaluation on these inputs
with the replacements recorded at the input deadline. Here soundness includes the accepted input
bound on the set of recipients still honest at the input deadline.
On such a prefix each recorded replacement has the same small lift
on $H$, so after successful verification $y_0$ is the vector
computed modulo $p$ on $H$. Let $y$ be
the desired public result on the original inputs with these same
replacements. For the release vector only, simulated senders add
\[
 \rho=\ell_S(y-y_0)
\]
to the terminal wires, where $T\subseteq S$ and $|S|\le t$.
Each simulated recipient uses the resulting release messages,
including its own entry. At the current set use $S=T$, and after a
disclosure use the new set. In the real execution $y_0=y$ and
$\rho=0$. Each correction for either execution is therefore
divisible by $FP$, has magnitude at most $RL/2$ and has residue
$y-y_0$ for the corresponding $y_0$. In particular the difference
of the two corrections has magnitude at most $RL$.

\begin{lemma}[Change of inputs]\label{lem:translate}
Consider a prefix with the conclusions of Lemma~\ref{lem:corr} for
completed checks, including the input bound on the then-honest
set if the input phase closed. Require correctness of the circuit
only if verification has passed. For fixed old and new inputs and the
specified output corrections, there is an injective change of the
honest random tapes outside $T$ preserving the stated observations.
The change is defined whenever the modified draws remain in their
sampling intervals. Each displacement is at most $L^{-1}$ times
the radius of its interval. The construction and its inverse take
polynomial time.
\end{lemma}
\begin{proof}
We give the changes first on shared integers, then on the dealers'
coins. Whenever a shared vector $Eu$ is to change by a multiple
$\eta$ of $FP$ coordinatewise, change its dealer inputs on $J$ by
$E_J^{-1}\eta$ and leave all other dealer inputs fixed. This changes
the required residues on $H$ and preserves every residue sent to $T$,
by Lemma~\ref{lem:den}. Use zero changes on unused coordinates.
The row norms of $E$ and $E_J^{-1}$ are bounded by $L$ and $L^2$
respectively.

\pa{Circuit wires}
Change an honest input representative by $\ell_T(x'-x)$. The change
to $\xi$ is the difference between this shift and the change to the
centered input, divided by $p$. All input submissions by $T$ remain
fixed. Proceed in topological order. For every gate whose masked
product has been sent, keep the king's view and reply fixed by
requesting
\begin{equation}\label{eq:shift}
 \Delta V=-\Delta(XY),\qquad
 \Delta Z=\ell_T\bigl(\Delta(XY)\bmod p\bigr),\qquad
 \Delta U=-\Delta Z .
\end{equation}
The prescription for $Z$ is the change that will occur if the reply
is used. It does not require knowing that reply. When release has
begun, replace $\Delta Z$ at each terminal gate by $\rho-\rho'$.
This has the same field residue by gate correctness and the common
target $y$. It preserves each honest release coordinate exactly. No other
gate uses this terminal wire.

Every wire difference is a multiple of $FP$ by induction. Indeed,
the input differences have this property, local additions preserve
it, and the two prescriptions for $\Delta Z$ both enforce it. In
particular, $\Delta(XY)$ is too. On $H$ the masked product
residues remain exactly fixed. Hence the same messages from $T$
lead to the same reply by an honest king, even when the reconstructed
integer is unrelated to the true product. A corrupt king sees the
same messages and sends the same replies. This argument applies
also if the reply later fails its range check.

\pa{Auxiliary products}
If the challenge has been delivered, set
\[
 \Delta A=\alpha\Delta X,\qquad \Delta B'=\Delta Y .
\]
These changes preserve both integers in~\eqref{eq:de}. In particular
$d,e$ are unchanged, as are the first field-zero tests, even in an
aborting run. If those tests pass, take
\begin{equation}\label{eq:shiftc}
 \Delta C_*=\alpha\Delta Z-d\Delta B'-e\Delta A.
\end{equation}
This makes the change of~\eqref{eq:sac} exactly zero over the
integers. The change also satisfies
\[
 \Delta C_*\equiv \Delta(AB')\pmod p.
\]
Indeed, substituting $d=\alpha X-A$ and $e=Y-B'$ in the field
leaves $A\Delta Y+B'\alpha\Delta X+\alpha\Delta X\Delta Y$.
Here~\eqref{eq:shift} ensures $\Delta Z\equiv\Delta(XY)$ even
when the original gate was wrong. If the first zero tests have
yet to pass, choose $\Delta C_*=\ell_T(\Delta(AB')\bmod p)$.
Before delivery of $\alpha$ set all auxiliary shifts to zero.
In all cases take
\[
 \Delta V_*=-\Delta(AB'),\qquad \Delta U_*=-\Delta C_*.
\]
Thus the earlier reconstruction of the auxiliary product is unchanged.
Choosing~\eqref{eq:shiftc} is important. Simply using a small lift
of the field difference at this step could change the integer seen
by a recipient of the last test.

\pa{Implementing the changes}
For either type of pair, use the rows of $E_J^{-1}$ to solve for
$\Delta u$ and $\Delta v$ from $\Delta U,\Delta V$. All requested
vectors are multiples of $FP$, and $\Delta V-\Delta U$ vanishes
modulo $p$. Lemma~\ref{lem:den} makes
$\Delta w=(\Delta v-\Delta u)/p$ an integer. In particular both
distributions to the parties in $T$ are unchanged. The same linear
solve realizes the shifts of $A,B'$.

For every private range test that has reached its opening step,
let $C$ denote the matrix in~\eqref{eq:windows} and $X^{\rm test}$
the vector tested. Request $\Delta Z^{\rm pad}=-C\Delta X^{\rm test}$
for its fresh pads. These are multiples of $FP$, so the solve
applies again. This keeps the actual row residues fixed even if a
corrupt dealer chose an arbitrary pad. Every unpadded test has
unchanged data. All votes, including failures, therefore have
the same causes. For an unfinished prefix, unused positions in
a batch receive zero requested changes. A pad not yet opened needs
no change. Once a simultaneous sending step begins, apply its rule
to the entire fixed vector. Nothing requires any later challenge
or any later adversarial message.

\pa{Leakage of the hybrid services}
We check the whole transcript offered to the adversary, including
offers that it rejects. Use the actual roster $H_0$ saved at each
call. If the owner of a raw distribution was corrupt at invocation,
its outgoing values, including defaults, are fixed. Thus both
leakage steps and the verdict are fixed. If the owner was honest,
its honest recipients received the residues of the same small
integer. This holds before and after the change, since the changed
coins remain in their sampling boxes. The recovered integer passes
in both cases. The two integers differ by a multiple of $P$, so
their reconstructed coordinates outside $H_0$ coincide because
$[n]\setminus H_0\subseteq T$. No honest coordinate is released
by this call. King replies are fixed coordinate by coordinate,
including when they are malformed.

In the zero checks the preliminary differences and then every
coordinate of $W$ are preserved before submission. On $H$ this
follows from the integer identities above. Every party in
$H_0\cap T$ has an unchanged local history. Thus the entire
reconstructed lists disclosed before the verdict are fixed even
on rejection. The ideal coins are unchanged. In the private
release all honest copies of every programmed coordinate, including
the local copy, are preserved. Consequently the local veto bits,
the submissions of honest veto dealers and the arbitrary messages
of corrupted ones are fixed. This includes the full leakage of
every veto test. A disclosure during an outstanding call does
not change its roster or expose its hidden service memory.

\pa{Size and reversibility}
We have $Fp\le L$, so $|\ell_T|\le RL/2$. All wire changes are
bounded by $RL$, and both factor changes by $2RL$. The auxiliary
factor changes are bounded by $R L^3$. Equation~\eqref{eq:shiftc}
has magnitude at most $R L^9$. The preceding bounds and the row norms
give the following loose estimates, including the last, possibly
partial, group in each solve.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Draw & Radius & Maximum displacement\\
\midrule
Input $\xi$ and ordinary $u_j$ & $R L^5$ & $R L^3$\\
Dealers for $A,B'$ and auxiliary $u_j$ & $R L^{14}$ & $R L^{11}$\\
Either $w_j$ & $R^2 L^{64}$ & $R^2 L^{54}$\\
Private test pad dealer at level $a$ & $R L^{a+4}$ & $R L^{a+3}$\\
\bottomrule
\end{tabular}
\end{center}
For example, both products before and after translation have magnitude
at most $R^2 L^{50}$. A test changes each data coordinate by at most
$R L^a$, the convolution adds at most $s$ terms and the inverse
contributes at most $L^2$. The gaps in~\eqref{eq:gap} ensure that
the small representatives plus their changes remain centered whenever
they are used as integers. Large values and unchecked test pads need
only satisfy residue identities.

To invert the map, exchange the inputs and corrections, keeping
the same $T,J$ and prefix endpoint. The wire shifts reverse by
induction because $\ell_T$ is odd and the king replies are fixed.
The auxiliary shifts reverse with the same $\alpha,d,e$ and the
same branch of~\eqref{eq:shiftc}. Every remaining change is a linear
solve or an integer difference, hence reverses too. This proves
injectivity even though the translation can depend on the coins
it changes. Only the forward execution needs the original bounds
for this inverse argument. The inverse uses the same centered lifts
and the recorded branch, without testing a second size hypothesis.
\end{proof}

\section{Statistical UC security}\label{sec:sim}

\subsection{Execution and ideal computation}

We use the environment formulation of UC emulation~\cite{Canetti}.
Synchrony is a resource~\cite{KMTZ}. We specify our round service
directly. We do not assume a realization of synchrony over a network
with arbitrary delays.

\pa{Sessions and scheduling}
A session identifier specifies the parties, circuit, slot owners,
parameters and schedule. Different invocations use distinct
identifiers, independent fresh tapes, separate queues and private
state. Every inner call is local to its parent session. An outside
machine can interact with the adversary, choose inputs, request
corruptions and observe the external outputs. It cannot address
a private subroutine or read the contents of a channel between
honest parties. The adversarial interface reports public event
labels, traffic lengths, invocation times and delivery marks.
The simulator supplies these events and the target corruption
records through the same interface in the ideal world. There is
no separately readable log of inner calls, queue activity or
ideal relay state. Scheduled private messages have public lengths.
Missing or malformed adversarial messages take the prescribed
defaults, with failure recorded at release.

In each sending step the round service takes the full outgoing
vectors of the then-honest parties before exposing any deliveries.
Rushing corrupted parties see messages addressed to them and
public sends and can then choose their messages. Previously
submitted sends are irrevocable. At the deadline the service closes
the slots and delivers private messages to their recipients and a
single consistent copy of each broadcast to every party. A party
newly corrupted during a step retains its prior sends. If it has
not yet sent, it acts under adversarial control. Delivery marks
fix which entries it has already received. Inputs to and responses
from ideal checks obey Section~\ref{sec:hybrid}. A check outcome
is common and fixed before any party acts upon it.

The environment can communicate with the adversary at every
external activation, interleave other sessions, and stop at any
prefix. It may suspend a session between activations. Whenever
its public clock advances, the service first executes all
prescribed honest actions and commits their sends. The scheduler
cannot skip an honest submission or substitute a default for it.
The registration rule below separately handles absent inputs. We count rounds of that clock. Corruptions are permanent
and may occur between any two visible events. They reveal the
entire retained state, including unused session coins and fixed
sends, even after an abort or delivery. A global corruption
notifies all affected sessions before returning their state as
one answer. Every affected session must respect its threshold.

\pa{Representing a sending step}
A private vector has two records. The first contains the honest
sends and marks the remaining positions pending. The second fills
those positions with the adversary's actual submissions. A zero in
a pending position is a placeholder. The sending roster and the
completion event distinguish it from a delivered zero. When a
dealer is corrupted between sending and enrollment, its earlier
send still counts, while the check uses the new roster. Service
offers retain all their submitted values through a veto or a
further disclosure.

For each holder keep its input and mask packets, its ordered
sends to the king and the king's replies. The king keeps the
full received arrays. At release each recipient keeps the two
arrays of output packets and the vote packets. Its own entries
include the residues it sent. Together with the public schedule,
the coins and the service responses, these records determine all
local computations. In particular a later disclosure uses the
actual packet of a dealer already corrupted at send time, even
if it differed from the dealer's nominal sharing. A disclosure
can be repeated to read the current record of a party already
under adversarial control.

\pa{The ideal functionality $\fmpc$}
Each activation has the same public session and party identifiers
in both worlds. Honest ideal parties relay private inputs and
deliver only the final external decision. The following internal
messages between the simulator and $\fmpc$ are private.
\begin{enumerate}
\item \emph{Register.} Each owner may supply its original input
once before the public start tick. Use zero for missing entries.
Record the same readiness and length information in both worlds.
A disclosure reveals the owner's original entries received so far
to the simulator, before any response to the corruption. This
remains possible after termination. A party corrupt from the
outset can have zero initial entries. Before start the real
protocol only collects inputs. It samples no session coins.
\item \emph{Fix inputs.} At the input decision tick the simulator
may abort, or submit one field vector for the slots of parties
then corrupt. Replace just those entries and freeze the resulting
vector. Subsequent corruptions leave it unchanged. The registration
and decision ticks differ because an owner corrupted before
sending can still choose its sharing.
\item \emph{Release.} The simulator may abort earlier. At the
release tick, after verification, it can request the common
result once. Evaluate $C$ on the frozen vector and give the result
privately to the simulator. The simulator can choose delivery or
common abort, including after this preview. At the decision tick
fix the same answer or abort for all honest recipients before
any external read. A missing decision causes abort.
\end{enumerate}
An early abort ends the computation with a common abort at the
corresponding tick. The round service holds the sole public
decision register. After abort it never advances the private
computation again, even if a preview is waiting for a decision.
The service still answers disclosure requests. Later reads and
disclosures cannot change the public decision. This functionality promises neither
fairness nor guaranteed output delivery.

\pa{Security criterion}
For every real adversary $\mathcal A$ we construct a single
simulator $\mathcal S_{\mathcal A}$, independent of the environment
$\mathcal Z$ and its auxiliary input $z$. For either choice of
resources $\mathcal R$ in Theorem~\ref{thm}, we prove
\[
 \left|\Pr[\mathsf{Real}^{\mathcal R}_{\Pi,\mathcal A,\mathcal Z}(z)=1]
 -\Pr[\mathsf{Ideal}_{\fmpc,\mathcal S_{\mathcal A},\mathcal Z}(z)=1]\right|
 \le 2^{-\lambda}.
\]
The observed bit is the environment's. The proof applies at every
finite execution horizon, even to unbounded choices of the outside
machines. In particular it applies to polynomial-time UC machines.
The simulator has polynomial overhead in the public parameters
and interaction length, in addition to running $\mathcal A$.

\subsection{Online simulator}

Run one copy of $\mathcal A$ and relay its exchanges with $\mathcal Z$
in order. Locally emulate the target parties, their private queues
and any ideal services used by the real protocol, including all
leakage before decisions. Record the actual order, labels and
delivery marks. Ordinary sessions in the context continue running.
There is no second, externally accessible copy of the simulated
session's queues. In particular the simulator cannot revise a
message already seen by an outside machine. The original inputs
of uncorrupted owners and the private state of $\mathcal Z$ are
unavailable to it.

\pa{A fixed corrupt set}
Run the protocol with the true inputs at corrupted parties and zero
inputs elsewhere. Abort if an input check fails. On acceptance, use
the messages from each corrupt input dealer to the honest parties
to extract its centered integer and reduce modulo $p$. Submit these
effective inputs to the ideal computation. After verification succeeds and before fixing the first
release vector, obtain the public result from the ideal computation.
At this tick the relay stores the result privately, even if the
local simulation has fallen behind on an exceptional tape. When
the simulation consumes the result it reads that buffer. The
input deadline is immutable, so deferring this read cannot change
the result or a later disclosure.
Use the latest set of corruptions at commitment to compute the
programmed output above. Corrupt messages at release can
still cause an abort. An accepted release must give the programmed
answer, since the shifted honest integer fits~\eqref{eq:gap} and the
release threshold. When verification has a false acceptance we
charge the entire event as an error.

\pa{Adding a corruption}
We give details because a fixed-set privacy statement alone need
not give an efficient adaptive simulator. Presample independent
tapes for all roles, retaining unused entries. The simulator
processes the initial corruptions $T_0$ before the first protocol
send. One can notify them successively starting with $T=\varnothing$,
without returning control between notifications. It maintains an execution with the actual original inputs
of parties already corrupted, zero elsewhere, and the actual
adversarial deliveries. Corruptions confined to other participants
are outside events. It extracts replacements precisely when the input range
check passes, using the recipients still honest at that time. This
timing matters. Before acceptance, a malformed submission can have
a different centered lift on a smaller set of recipients. After
acceptance the extracted lift is small and remains unique on every
later honest set. If a dealer sent honestly before being corrupted,
extraction gives that dealer's actual input.

On a request for party $j\notin T$, obtain its original input,
set $T'=T\cup\{j\}$, and change that one dummy input to its actual
value. Apply Lemma~\ref{lem:translate} to the prefix ending just
before answering the request, using the \emph{old} $T$. In particular
$j$ is still an honest participant in this change of tapes.
Recompute the affected honest states from the private messages
and the recorded actions of the adversary. Give $j$'s new state to
the adversary and continue with $T'$. This uses only the history
already available. Before the input round the simulator can use
the same change on the presampled tape. No input packet has yet
been fixed.

After release starts, use $\rho=\ell_T(y-y_0)$ for the old execution
and $\rho'=\ell_{T'}(y-y_0')$ for the new one. Compute $y_0'$ by
evaluating the circuit on the new dummy assignment and the same
recorded replacements. A replacement for a corrupt dealer is unchanged
because its messages are fixed. On an accepted sound prefix the small
integer determined at input acceptance remains the same on any remaining
honest subset of size at least $h$, by~\eqref{eq:gap}. Both
corrections are multiples of $FQ_T$. The old release coordinates are therefore
preserved, and the correction at the newly exposed party vanishes
modulo $q_j$. This covers requests after output, including a release
veto. During a sending step already fixed at the time of corruption,
the simulator preserves public sends and every send incident to
the old set, including sends in transit. It recomputes the new
party's whole state, including its own fixed sends. After commitment
of the release vector every entry of that vector stays fixed.

\subsection{Interactive reference experiments}

\pa{Fixing outside randomness}
For the proof only, stop just before the target samples its coins.
Fix the preceding history, including all original target inputs,
and presample the remaining outside tapes. These include the
environment's and adversary's tapes and the coins for other
sessions and their services. Fix tapes, not the future transcript,
chosen inputs of other sessions, corruption order or stopping time.
A target that never starts has identical registration behavior
in both worlds. For a started target the fresh target tape is
independent of the fixed data. It includes its local ideal coins
in the hybrid. They have the same uniform law in the simulator.

The outside system is now a deterministic interactive machine.
Induct over its activations. Given equal observations it makes the
same next scheduling choice, auxiliary computation, message,
input, stop or corruption request. The tape change preserves the
target's public events, all earlier disclosures, leakage and
the messages already visible to that system. Hidden private sends
are recomputed up to the same position in the queues. A new
disclosure uses the changed state before it becomes visible.
An honest output read agrees by Lemma~\ref{lem:corr} and the
terminal correction, including an abort. Thus the preserved prefix
includes the entire outside interaction, even with simultaneous
corruption of several sessions. This induction applies also to
a prefix ending before completion. The inverse in the proof can
rerun this deterministic machine. The actual simulator never
reruns an external activation.

\pa{Reference executions}
For each $T\supseteq T_0$ of size at most $t$, run a reference
experiment from the beginning with true inputs on $T$, zeros off
$T$ and the initial corrupt set $T_0$. Stop at the first request
to corrupt a target participant outside $T$. The adversary makes its usual online choices. A party in
$T$ acts honestly until its corruption. At the input deadline use
the actual set of corruptions so far to record replacements. At
release use the correction
for $T$, with the actual ideal answer determined by the original
inputs and the recorded replacements. The correction is computed
only after the last check. Consequently Lemma~\ref{lem:corr} applies
to each reference experiment. While fixing a trial for that lemma,
the outside machine sees only the allowed evaluations of a fresh
dealer before its first sum broadcast, or the fresh ideal candidate
after the errors are fixed. In particular the probability statement
does not condition on $T$ being the set selected by the adversary.

\pa{Records used for replay}
For the proof, retain an enlarged record. In addition to the
adversary's view, retain the vectors of residues used for openings to
the king or a check recipient, the king's replies, all visible
service offers, frozen rosters, public broadcasts, delivery marks,
external messages and the public result at delivery. Private mask
distributions to honest holders stay hidden even when a holder is
also the king. At disclosure include that party's entire presampled
tape, including its unused entries. The record excludes the private
coins of all remaining honest dealers.

For the three-service proof we may additionally retain the integers
whose residues give the masked products, the two verification lists
and the terminal openings. For a large unchecked component use the
fixed lift of the submitted residues in the arithmetic record.
This gives a convenient description of the opening to the king
even if some senders replace their coordinates. The channel
controller projects each integer to the required positions, inserts
the actual corrupt sends and returns only the prescribed messages
and service offers. This projection is causal. It obtains no extra
leakage from a bounds call by an honest owner. In particular
the enlarged record need not be stored by any party.

Here is how the record fixes the arithmetic for one change. Use the
old $H$ as the set of dealers for the moment calculation. For each
small mask row write its value as the contribution from $H$ plus
an offset. The offset is the centered CRT lift on $H$ of the
\emph{aggregate} contribution from $T$. The latter residues are
known even for a party that acted honestly before disclosure.
For a checked row the total and the contribution from $H$ have
magnitude at most $RL^{24}$ and $RL^{15}$, respectively. Their
difference lies inside the centered interval on $H$, proving
the decomposition over $\Z$. The same offset works after the
change by the displacement bounds. Large masks and pads require
only congruences. For a replaced input subtract its unchanged
nominal input sharing, including its unused quotient coin, from
the recorded lift to obtain the fixed offset. These choices allow
both passes to use the same schedule, even if the king is honest
and its private replies are invisible to the adversary. When
verification passes, a terminal product agrees in the field with
the corresponding clear output. The correction can thus use that
product in place of the clear output. The change preserves gate
correctness by induction, so this holds in both passes.

\pa{Injection at a cut}
At any prefix of the simulation after successful changes, the
maintained tapes and history agree with the reference experiment
for the current $T$ up to that point. For fixed $T$ and a specified
checkpoint, the map from initial tapes reaching it to those reference
tapes is injective. Replay the reference execution to recover the
corruption order and the prefixes immediately before each disclosure.
Undo the last change on its prefix with the old set, then repeat in
reverse order. The original inputs and adversary coins are fixed in
this counting argument. Later changes preserved every disclosure
already made. Unused tape entries were retained, so this recovers
the entire initial tape. At the instant of a new disclosure,
the adjusted prefix is the reference prefix for $T'$ because
the new input was changed from the start, the previous observations
were preserved and the newly disclosed state was recomputed.
The same inversion applies at a first bad checkpoint, before
making any change that needs its validity.

In the broadcast protocol the simulator checks the bound after
each accepted range call and the gate equations at successful
verification. Immediately
after a change it rechecks all completed conclusions on the new
honest set, before answering the request. The argument up to this
point uses the bounds on the \emph{old} set. Indeed every small
value needed to replay an accepted step, plus its displacement,
has magnitude below $RL^{40}<Q_{H'}/2$ for the new honest set
$H'$. Its residues there determine exactly the translated integer,
even when it exceeds the nominal bound that is about to be
rechecked. Opened rows and verification messages agree by their
residue equations. No smallness claim about a large mask or
unchecked pad is needed. Thus inversion works through the change
entering a first failed recheck.

On the first detected false acceptance, failed recheck or
out-of-interval change, the simulator uses zero for outstanding
replacements if needed. It takes any still available abort option,
fills remaining slots with fixed records of the required format,
and answers later disclosures using those records. It preserves
every decision already fixed, including pending deliveries and
aborts. This makes the experiment total
without exposing a special failure signal.

In the three-service hybrid we instead continue the simulation
on every tape. For a translated draw $z$ of radius $M$, store the
integer
\[
   \bigl(\max(0,z+M)\bmod 2M\bigr)-M .
\]
This is the identity on the sampling interval. A failed internal
recheck after a corruption can leave the arithmetic state at its
previous phase.
Use zero vectors of the scheduled lengths for missing residual
or terminal arrays. The public controller keeps the deadline and
decision rules above. A successful public result must come from
the one ideal preview. If there is no such decision, it reports
abort. After the release tick any request for the result is
answered from the buffer. The proof below charges the first
failure, so it does not require agreement of transcripts after
that failure.

Group observations into segments ending just before each disclosure,
with a final segment for completion and empty segments as needed.
For counting, charge a tape at the start of a segment if the reference
experiment for its current $T$ has any false acceptance on $H$
before leaving $T$. This may charge a future event. The simulator
itself uses only completed checks. An accepted check or a recheck
that first fails within this segment is covered by the charge.
At each of at most $t+1$ cuts the earlier injection applies to
all tapes uncharged until then. For fixed $T$ the union of the
bad trials has probability at most $(D+10)2^{-s}$ by
Lemma~\ref{lem:corr}. Taking the union over sets and cuts gives
the convenient upper bound
\begin{equation}\label{eq:bad}
 2^n(n+1)(D+10)^2\,2^{-s}.
\end{equation}
In particular, an uncharged run satisfied the input bound on the
actual honest set at the deadline. Later changes preserve the
submitted residues of every dealer already corrupt at that time.
Thus uniqueness on smaller sets continues to apply to the recorded
replacements. No conditioning on the corruption pattern is involved.

At the same cuts charge any tape with a draw among the first
or last $M/L$ integers of its sampling interval of radius $M$. One change
then fits on every uncharged tape. There are at most
$2^{12}(N+s)^2$ integer draws. Indeed the four private lists
(inputs, ordinary masks, auxiliary factors and auxiliary low masks)
have at most $I+4g$ entries in all, and use at most
$4(I+4g+4s)$ pads. A vector of length $u$ needs at most $2u+n$
dealer draws per component type. Counting input coins, four
components of double masks, two auxiliary factors and the pads
gives at most $44(N+s)$ draws. Since $L$ divides each $M$, the
two ends have combined mass $1/L$. Apply the same injection
and $2^n(t+1)\le 2^{2n}$ to bound the boundary charge by
\[
 2^{13}(N+s)^2(n+2)\,2^{-(B-2n)}.
\]
Here $B-2n\ge 2s$. Using $D+10\le4(N+2)$,
$n+2\le2^n$, and $(N+s)^2\le4\cdot2^s$ gives a sum with
\eqref{eq:bad} at most $2^{-\lambda-1}$.

Finally, on a good simulated run, change all remaining dummy inputs
to their true values using the final $T$, and replace the output
correction by zero. If release was never reached no correction is
needed. This gives an actual real execution with the same view and
honest outputs. Its tape determines the final $T$ and the adversary's
actions. Undo this last change and then the earlier ones as above.
We have an injection from good simulator tapes into real tapes
of the same probability, since every draw is uniform on a fixed
finite set. Matching that mass proves the statistical distance
bound for the fixed outside machine. The matched records have
identical environment output bits. Averaging over the outside tapes
and start history proves the stated one-session inequality. The
online simulator processes each request once, and recomputes
only hidden local data at most $t$ times. Its integer sizes, memory
and number of operations per session are polynomial.

\subsection{Concurrent composition}

We give the replacement argument explicitly to track the error.
For a bound of $m$ started sessions, order starts by the external
schedule, breaking ties by the public identifier. World $j$ uses
the ideal computation with the above emulation for the first $j$
starts and the real protocol thereafter. A dormant registration
uses no protocol randomness. Allocate a fresh tape at the first
successful start for its identifier. All emulations share one
copy of the adversary. A single corruption event collects all
local states before returning control, so the adversary sees the
same affected identifiers and disclosure order. An environment
can choose each new circuit and its inputs using previous traffic.

Compare worlds $j-1$ and $j$. They have identical behavior until
the $j$th start. If that start occurs, the rest of the system,
including all earlier ideal emulations, is precisely an outside
machine of the kind fixed above. The two observed bits differ
in acceptance probability by at most $2^{-\lambda}$ conditional
on each common start history, after averaging over the other tapes.
An absent start contributes zero. Summing these differences gives
at most $m2^{-\lambda}$ for common $\lambda$. If $\lambda_j$ is
chosen adaptively before the $j$th start, the bound is
$\sum_{j=1}^m\mathbb E[\mathbf 1_{\{j\ {\rm starts}\}}2^{-\lambda_j}]$,
using the common prefix law for each adjacent pair and zero on
an absent start. This establishes statistical UC
emulation for the specified session interfaces. It does not cover
shared randomness or direct cross-session access to private
subroutine state.

\section{Cost and the static variant}

\pa{Three-service hybrid}
Write $W=nw=O_\eps(B)$ and $g=G+o$. Each distribution to all
holders, opening to the king or return vector from the king
costs at most $W$ bits. There are
\[
 I+4n\ceil{g/h}+4g
\]
singleton bounds calls. The four dealer lists are the ordinary low
component, the two auxiliary factors and the auxiliary low
component. The four replies per gate concern the ordinary product,
the auxiliary product and the two preliminary differences.
Each call costs $O(W)$ bits, including honest submissions, possible
disclosure of all honest coordinates, recovery of the corrupted
coordinates for their one adversary and $O(n)$ decision bits.
The two unchecked components cost another $2n\ceil{g/h}W$
bits to distribute. The direct zero calls check at most
\[
 h\left(\ceil{2g/h}+\ceil{g/h}+\ceil{n/h}\right)
 \le 3g+n+3h
\]
entries with padding, each at cost $O(W)$ including disclosure of
the whole sharing. Distributing the $n$ vetoes costs $nW$ bits.
Release costs $noW$ bits. The coin calls together use $O(ns)$
bits, including all deliveries, since $\lambda\le s$.
There are no calls proportional to $s$ per layer.
Since $h>n/2$, these charges sum to $O_\eps((N+n+no)B)$.

Products, centered reconstruction and conversion to all residues
use product and remainder trees in quasilinear time in their
total bit length. For each ideal test, building a tree on the
actual honest subset, reconstructing, testing the integer and
computing all disclosed coordinates take $\soft_\eps(B)$ work per
entry. The coin calls use $O(ns)$ work. These charges count the
ideal services as centralized computations. A distributed
implementation of the same interfaces would require its own
analysis.

\pa{Private channels and broadcast}

One dealer distribution costs at most $nw=O_\eps(B)$ bits in total.
An opening to one party costs the same, as does a reply sent as
one residue per holder. In particular, for each reduction the
traffic towards the king and the traffic away from it are each
$O_\eps(B)$. The auxiliary product costs one more reduction, and
verification uses two more reconstructions and replies. Each
field-zero check has $n$ openings per $h$ entries. Each vector of
distributed masks uses $n$ distributions per $h$ entries, with
constant multiplicity for double masks. The input phase costs one
distribution per input in addition to its checks.

For a list of $u$ entries the range test has $4s\ceil{u/s}$ openings
and at most this many pads. There is one seed per call. A public
challenge of $k=O(s)$ bits takes
\[
 O\left(n^2\ell\ceil{\frac{k}{(n-2t)\ell}}\right)
 =O_\eps(n^2\log(n+1)+nk)=O_\eps(sB)
\]
bits, counting both private sends and public deliveries.
Vetoes cost $O(n^2)$ bits per stage. There are constantly many
calls outside evaluation and one per layer inside. Preprocessing
therefore uses $O_\eps((g+s)B)$ bits. The inputs, circuit and
verification together use $O_\eps((I+g+(D+1)s)B)$ more, and
release uses $O_\eps(noB)$. The checks have constant round count
per stage, proving the communication and round bounds.

\pa{Bit work}
Each holder
can compute the range test by polynomial multiplication. For $E$
the required moments are the first $h$ coefficients of
\[
 \sum_{j=0}^{n-1}\frac{u_j}{1-jz}.
\]
Use a balanced tree to add the fractions, then invert the denominator
as a truncated series. Its constant term is one. For $E^\top$
use multipoint evaluation with monic divisors. Both algorithms
work over $\Z/q_i\Z$. One can multiply length-$k$ polynomials
by integer multiplication with $O(w+\log(k+1))$ bits per coefficient
before reduction. Thus a length-$k$ block at a holder costs
$\soft(k w)$ bit operations for $k=O(s+n)$. The $n$ holders together
pay $\soft_\eps(kB)$. Every holder reduces the common $\alpha$ modulo its own $q_i$
once for reuse, at total cost $\soft_\eps(nB)$. All subsequent
gate arithmetic on local residues costs $\soft(w)$ per gate at
each holder. The $O(g/h+1)$ groups for each dealer list each
need $\soft_\eps(nB)$ work for the moments. This includes the
partially used last group. Together with the ideal computations
above this gives the hybrid work bound.

In the broadcast variant each block of public coins costs
$\soft(n^2\ell)$ work in total. There are $n$ senders evaluating
polynomials and $n$ recipients interpolating and checking degree,
each using fast algorithms over the binary field. Multiplying by
the number of blocks fits the communication estimate up to
logarithmic factors. Each party can sieve for the $n$ prime bases, raise them to
the required powers and build CRT trees in $\soft_\eps(B)$ work.
Indeed the $n$th available prime is $O(n\log n)$ by the prime
number theorem. Setup costs $\soft_\eps(nB)$ in total. Public
field constants can be compiled once to residue vectors in
$\soft_\eps(B)$ work per constant.

\pa{Static corruption and arbitrary depth}
For a fixed corrupt set, replace only the per-layer unpadded checks
of the king's online replies by the following check. Before evaluation
draw a public list of $a=4(\lambda+4)$ reviewers, or use every party
if $a\ge n$. Each draw reduces a fresh uniform $\ceil{\log(4n)}$-bit
integer modulo $n$. The chance of a corrupt reviewer is at most
$t(1/n+1/(4n))\le5/8$. The cost of drawing the list once is
$O_\eps(sB)$ since $k=O(n\log(n+1))$ when sampled and
the general coin charge is $O_\eps(n^2\ell+nk)$.
The probability of reaching evaluation with no honest reviewer is
at most $(5/8)^a<2^{-\lambda-1}$.

For each reply each holder sends the received coordinate to every
listed reviewer. Each reviewer reconstructs the full CRT and
requires magnitude $<p$. Only the listed reviewers need broadcast
a veto bit for these checks, once per layer. With an honest reviewer
the check enforces a stronger bound than the unpadded test. All
these messages are preserved because the original replies are
unchanged. The price is $O_\eps(\min(n,\lambda+1)B)$ per gate,
with no $sB$ charge per layer. Empty layers are removed. This
establishes the static bound of Theorem~\ref{thm}. A public list
cannot justify the same argument for adaptive corruption.

\section{Conclusion and Open Questions}
In the three-service hybrid we reduce the prime bit length
sufficient for both linear communication and quasilinear work
from $n^2\log n$ to $n\log n$ under the conditions of
Corollary~\ref{cor:fixed}. The adaptive UC proof applies at
arbitrary depth and includes the disclosures of the ideal checks.

Can the protocol with private channels and broadcast attain the
same adaptive bounds without a per-layer charge of $sB$?
Can one extend the prime-field result to arbitrary finite fields,
including small characteristic where the factor $(n-1)!$ may
vanish?

\clearpage
\appendix
\section{Formal verification}\label{sec:lean}
\small\raggedright
The
\href{https://github.com/guyz/papers/tree/main/2026/mpc/active-crt}{source
and verification guide} use Lean 4.36.0 and Mathlib
\texttt{fc4f59e577fe}. Names below omit \texttt{CRTActive}.
Write \texttt{W} for \texttt{Hybrid.Wire}.

\pa{Main theorem}
\texttt{W.Source.statisticalUC} in \texttt{Adaptive/Theorem.lean}
bounds the difference in acceptance probabilities of every test by
$m2^{-\lambda}$. The real side executes the round controller.
The ideal side uses the registered computation and a fixed simulator
with a private buffer at release. The parameters are a finite menu
of ordinary arithmetic programs, assignments of parties to global
identities injective in each session, a start limit $m$, a common
$\lambda>0$, a finite lottery independent of the session tapes,
and an arbitrary terminating outside driver for each lottery
outcome. The driver can branch on every reply, interleave sessions
and stop at any prefix. The theorem requires no transcript,
soundness, simulation or isolation hypothesis.

\pa{Programs and parameters}
\texttt{W.Source.Program} takes the public parameters of
Theorem~\ref{thm}, including $p>2^s$, $n$ distinct prime bases
other than $p$ with a supplied bit cap, a king and an input owner
map. Wires are indexed from the most recently computed value,
followed by input slots. Out-of-range initial slots are zero.
The compiler handles addition, subtraction, multiplication, scalar
multiplication and constants, and appends a copy for each listed
output. \texttt{W.Source.nodup} proves the group and row allocation
injective. \texttt{W.Source.Program.evaluation} proves that selecting
the published positions gives the ordinary field outputs.
\texttt{W.Design.holders} and \texttt{W.Honest.full} derive the
surviving-set and full-set CRT inequalities from
\texttt{Parameters.crtGap}. \texttt{W.Source.Program.allHonest}
runs the actual machine for every input and tape on the public
schedule without corruptions or vetoes and obtains these outputs.

\pa{Arithmetic and translation}
\texttt{clears}, \texttt{scaledInverse}, \texttt{coefficientBound}
and \texttt{liftVector} give the factorial denominator, inverse
identity and entry bounds on every subset.
\texttt{pairLift} couples the shifts under $\gcd(p,Pm!)=1$.
These results use
\texttt{Nat.factorial\_mul\_factorial\_dvd\_factorial} and
\texttt{Polynomial.eq\_of\_degrees\_lt\_of\_eval\_index\_eq}.
\texttt{Circuit.solvable}, \texttt{Circuit.openingsEq},
\texttt{Branch.recover} and \texttt{Branch.displacement}
treat nested correction moduli, the specified interpolation rows
and the prescribed bounds on the source assignment.
\texttt{Hybrid.Spec.change} instantiates the shift, proves equality
of the retained observations and supplies an inverse from the new
endpoint. It uses the actual finite boxes and the old set of
corruptions, including when a release is already committed.

\pa{Adaptive security}
\texttt{Interaction.Freeze.independent} fixes the gate list before
the challenge. \texttt{Signals.identities} and
\texttt{Hybrid.Spec.sacrifice} use the resulting field equation
and \texttt{Checks.sacrificeTrial} to control false acceptance.
\texttt{Replay.System.posInj} handles the first failure and
\texttt{Replay.System.recover} includes the final change of
assignment. \texttt{Interaction.Kernel.secure} and
\texttt{Hybrid.Spec.single} use these injections and the box count
to bound every test of the interactive arithmetic process.

\clearpage
\pa{Ideal access and decision}
\texttt{Hybrid.Spec.simulator} can request only the operations
of the ideal interface. A successful disclosure returns the newly
exposed owner's entries. The functionality chooses the replacement
roster from its own state. \texttt{Hybrid.Spec.persistentRun}
proves that enrollment, the grant and any delivery are immutable.
\texttt{Hybrid.Spec.realMachine\_eq} and
\texttt{Hybrid.Spec.idealMachine\_eq} identify the two interactive
machines with the comparison processes on each tape.
\texttt{W.Authority.noEarlyPreview} excludes early access.
\texttt{W.Cache.atRelease} fills the buffer at the public release
boundary and \texttt{W.Cache.sameRun} proves equality for every
continuation. \texttt{W.Cache.residualSlots} and
\texttt{W.Cache.releaseSlots} prove the public lengths even
on exceptional paths.
\texttt{W.Source.Program.idealOutput} identifies each ideal success
with clear evaluation at the frozen deadline.
\texttt{W.irrevocable} proves that a public decision and the
delivered mail remain fixed after any further commands.

\pa{Channel actions}
The formal unit of interaction is a synchronous event of
Section~\ref{sec:sim}. Each event handles a vector, including the
parallel offers of one service step. Public positions and the two
sending cuts encode delivery marks. \texttt{W.everyCut},
\texttt{W.heldColumn} and \texttt{W.heldInput} account for the
retained arrays and the actual packets submitted by corrupt senders.
\texttt{W.Residues.adaptive} proves clock alignment, local operand
consistency, the next physical sends and service offers, and
agreement with each remaining honest recipient's terminal mailbox
on every adaptive prefix. It uses the honest-subset gap for each
legal roster. \texttt{W.challengePrefix} and
\texttt{Network.extendSecure} include the unused bits of the
parallel coin calls. \texttt{W.Alignment.delivery} proves agreement
even on an exceptional challenge. The statistical argument is
needed to compare that common answer with the ideal output.

\pa{Concurrency}
\texttt{W.Population.executionExtends} fixes registrations and
started inputs. \texttt{W.Population.synchronizedWorlds} and
\texttt{W.Population.jointDisclosure} check the global corruption
rule. \texttt{Network.Bank.response} isolates one session after
fixing the other tapes. \texttt{Network.choose} covers a description
selected from prior observations, using \texttt{Equiv.piSplitAt}
to isolate its fresh randomness.
\texttt{W.Population.Allocation.execute\_eq} justifies assigning
tapes in start order. Registrations can outnumber the available
starts. The bound does not scale with the size of the menu.

\pa{Cost and scope}
For $c_0\le\kappa\ceil{\log(n+1)}$,
\texttt{W.Source.Program.accounting} bounds the specified traffic
expression. \texttt{W.Source.sufficient} and
\texttt{W.Source.Program.linear} give the explicit prime length
in Corollary~\ref{cor:fixed} and linear communication when
$I+no\le dG$. The conversion from scheduled actions to traffic,
prime availability, bit-operation estimates, simulator running time
and the extension to varying security parameters are paper arguments.
The formalization uses authenticated synchronous events directly.
It does not implement a network stack. For the separate broadcast
protocol, \texttt{Protocol.Experiment.security} uses hypotheses on
messages and challenge records. The broadcast protocol and the static
variant have no corresponding end-to-end machine theorem here.

\begingroup
\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{BEP}
A.~Bienstock, D.~Escudero and A.~Polychroniadou.
\emph{Actively Secure MPC with $O(|C|)$ Computation and Communication
via CRT}. CRYPTO 2026.
\href{https://eprint.iacr.org/2026/1270}{IACR ePrint 2026/1270}.
\bibitem{Canetti}
R.~Canetti.
\emph{Universally Composable Security: A New Paradigm for Cryptographic Protocols}.
\href{https://eprint.iacr.org/2000/067}{IACR ePrint 2000/067}.
\bibitem{KMTZ}
J.~Katz, U.~Maurer, B.~Tackmann and V.~Zikas.
\emph{Universally Composable Synchronous Computation}.
\href{https://crypto.ethz.ch/publications/KMTZ13.html}{TCC 2013, pp.~477--498}.
\bibitem{GJMW}
S.~Garg, A.~Jain, P.~Mukherjee and M.~Wang.
\emph{Scalable Multiparty Computation from Non-linear Secret Sharing}.
CRYPTO 2024, pp.~384--417.
\href{https://doi.org/10.1007/978-3-031-68397-8_12}{Springer}.
\bibitem{HPW}
A.~Hegde, P.~V.~L.~Pham and M.~Wang.
\emph{Multiparty Computation with Minimal Overhead without Circuit
Transformation}. CRYPTO 2026.
\href{https://eprint.iacr.org/2026/2891}{IACR ePrint 2026/2891}.
\end{thebibliography}
\endgroup
\end{document}